\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\IfFileExists{txfonts.sty}{\usepackage{txfonts}}{\usepackage{lmodern}}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Quantum syndrome averaging and thermal entanglement in the three-dimensional fermionic toric code},pdfauthor={Mark Gladden},pdfsubject={Quantum syndrome averaging and thermal entanglement}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\spanop}{span}
\newcommand{\id}{\mathrm{id}}
\newcommand{\I}{\mathbf 1}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\cT}{\mathcal T}
\newcommand{\cS}{\mathcal S}
\newcommand{\cA}{\mathcal A}
\newcommand{\cM}{\mathcal M}
\newcommand{\cF}{\mathcal F}
\newcommand{\cC}{\mathcal C}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\newcommand{\ket}[1]{\lvert #1\rangle}

\newcommand{\inner}[2]{\langle #1\vert #2\rangle}
\newcommand{\Dtr}{D}
\newcommand{\hfun}{h}
\newcommand{\epsH}{\varepsilon_H}
\newcommand{\epsz}{\varepsilon_0}
\newcommand{\Qf}{Q_4}
\title{Quantum syndrome averaging and thermal entanglement\\in the three-dimensional fermionic toric code}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
We study whether thermal entanglement in a three-dimensional fermionic toric code survives on-site Hamiltonian perturbations that need not preserve its checks. The underlying degrees of freedom are bosonic qubits. Physical-check averaging gives an exact expansion in time-ordered quantum activities while retaining the logical multiplicity of each syndrome. Local filling makes short activities central; summing them first yields a positive reference and a relative bound on the remaining matrix-valued terms. The resulting trace-distance estimate is uniform under conditioning on any syndrome, irrespective of its probability. For centered on-site fields, the minimum support of a nonidentity invariant Pauli is four. This cancels histories with a singly used site below that threshold and improves the small-field activity bound, while retaining a necessary four-site tail. Combined with the stated lattice and cleanup constructions, the estimate gives a common witness separating the perturbed Gibbs states from mixtures prepared with sublinear bosonic causal radius. A separate measurement application gives paired soundness and honest-detector completeness bounds at each fixed preparation resolution. The explicit field and noise windows are conservative existence bounds.
\end{abstract}
\vspace{0.8em}]
\section{Introduction}\label{sec:intro}
The finite-temperature survival of a classical topological sector need not imply quantum long-range entanglement. Zhou, Cheng, Rakovszky, von Keyserlingk, and Ellison established the relevant positive example: low-temperature states of the three-dimensional fermionic toric code cannot be approximated by mixtures of short-range-entangled pure states~\cite{zhou2025}. Their construction combines removal of short magnetic loops with the entanglement obstruction associated with emergent fermions. The present work takes that mechanism as its starting point and asks how it behaves under local Hamiltonian perturbations that need not commute with the reference checks. The word ``fermionic'' describes the emergent point excitations; the physical system is a tensor product of qubits.

There are two distinct difficulties. First, averaging a Gibbs state over the reference checks is not the same as averaging the perturbation inside an ordinary classical exponential. Imaginary-time ordering must be retained. Second, on a torus the physical checks do not form a complete eigenbasis: each admissible syndrome has a logical multiplicity. An averaged operator can therefore remain matrix valued within a syndrome sector. A locality argument for a complete stabilizer basis does not by itself resolve this problem.

Our main technical result is a normalized form of quantum syndrome averaging. It isolates the short activities that are scalar in each physical syndrome sector, constructs their positive central partition operator, and bounds the remaining activities \emph{relative} to that operator. The resulting estimate survives normalization in arbitrarily unlikely sectors. The physical application uses local filling in a specified cochain realization of the fermionic toric code and a charge-selection rule for on-site fields. Together these give an explicit sufficient region for the loop estimate needed by a common entanglement witness. Theorem~\ref{thm:normalization} isolates this analytic result from its lattice application in Theorem~\ref{thm:physical}.

The physical mechanism has three steps. Short magnetic loops can be removed by a local channel. In the resulting loop-free patches, deformable fermionic strings obstruct bosonic shallow preparation, even when electric excitations remain. A small Hamiltonian perturbation is handled by proving that the probability of long magnetic components remains small; no approximation of the original Gibbs state by its own twirl is required.

Thorngren's gauge-averaging method provides the closest conceptual predecessor~\cite{thorngren2026}. Its classical theorem uses a common diagonal basis for the Hamiltonian and perturbation, and controls the local interaction obtained after symmetry averaging. Here the reference Hamiltonian is commuting, but the perturbation is quantum and the invariant algebra need not be commutative. We use the classical hard-core cluster theorem only on its central short-activity subalgebra. The connected-expansion methods of Fr\"ohlich, Rey-Bellet, and Ueltschi~\cite{froehlich2001}, and the analysis of classical restrictions by De Roeck, Maes, Neto\v{c}n\'y, and Sch\"utz~\cite{deroeck2015}, supply important methodological context. The latter also shows why locality after restriction cannot be assumed without conditions.

The quantum entanglement step has its own predecessors. Quantitative overlap bounds from anomalous symmetry, including a mixed-state bound, were developed by Li, Lee, and Yoshida~\cite{li2024}; Hsin, Kobayashi, and Prem establish the broader higher-form-anomaly connection~\cite{hsin2025}. We give the model-specific hypotheses and an explicit bosonic-ancilla version of the overlap argument. We do not claim a new general anomaly principle, a new general cluster criterion, or a self-correcting quantum memory.

Other thermal stability results answer different questions. Ma, Khemani, and Sang construct local channel continuations along paths satisfying a stable-clustering condition~\cite{ma2026}. Zhang and Gopalakrishnan prove weak-decoherence stability for commuting-Pauli Gibbs states under their specified stabilizer-mixing channels~\cite{zhang2025}. Neither hypothesis is inferred here merely from the magnetic-loop estimate. Our entanglement criterion is a global obstruction to preparation. Bounds on quantum correlations or PPT relative entanglement between separated regions, such as those of Kuwahara and Saito~\cite{kuwahara2022}, concern different diagnostics and are compatible with this criterion.

The measurement application asks a narrower operational question. Local error correction as a route to finite-resolution topological witnesses has been developed by Cong et al.~\cite{cong2024}. Here an ideal physical Pauli mask makes a fixed detector usable for one-sided witness soundness. A tolerated density of bad local patches then permits both a soundness bound and an honest-detector completeness bound with a positive local mask tolerance at each fixed preparation radius. The allowed tolerance decreases when that radius increases. This distinction matters: it is not a fixed-noise certificate of arbitrarily long-range entanglement.

We organize the analysis by dependencies rather than by the order in which the results were obtained. Section~\ref{sec:main} states the model and physical criterion. Sections~\ref{sec:averaging} and~\ref{sec:charge} establish the normalized expansion and charge-filtered estimates. Section~\ref{sec:witness} supplies the loop and preparation bounds, and Section~\ref{sec:masks} gives the measurement application. The appendices expose the geometric and operator arguments needed to assess those statements. A separate deferred-findings note preserves useful detector and reference-budget variants.

\section{Model and stability criterion}\label{sec:main}
\subsection{Physical checks and the perturbation}
Let $K_L$ be the periodic Freudenthal triangulation of a cube of side $L$, with six tetrahedra per unit cube and a fixed global vertex ordering. There are $12L^3$ triangular faces and $7L^3$ edges. Put a bosonic qubit on each face, so $N=12L^3$. A face anchor is the lower corner of its local unit-cube lift; distances are periodic maximum-coordinate distances between anchors. Periodic seam charts retain the global branching.

We set the lattice spacing and Boltzmann's constant to one; $\beta$ therefore has inverse-energy units. All chain and cochain arithmetic below is over $\F_2$. For face cochains $x,y$, define the local cup-product matrix $C$ by
\begin{equation}\label{eq:cup}
 x^{\mathsf T}Cy
 =\sum_{0123}\bigl(x_{023}y_{012}+x_{013}y_{123}\bigr).
\end{equation}
The reference checks and Hamiltonian are
\begin{equation}\label{eq:model}
\begin{aligned}
 A_t&=Z^{\partial t},&
 B_e&=X^{\delta e}Z^{C^{\mathsf T}\delta e},\\
 H_0&=-J_e\sum_t A_t-J_m\sum_e B_e,
\end{aligned}
\end{equation}
where $J_e\geq0$ and $J_m>0$. These checks use the simplicial modified Gauss law of Chen and Kapustin~\cite[Sec.~II.3, Eqs.~(22), (24), (30)]{chenkapustin2019}. Chen and Tata~\cite{chen2023} develop the higher-cup construction more broadly. Appendix~\ref{app:model} fixes signs, relations, and local fillings.

The primal/dual convention is summarized in Table~\ref{tab:lattice}. Occupied magnetic checks form a primal edge graph, rather than a path on the tetrahedron dual graph.
\begin{table}[t]
\centering\small
\begin{tabularx}{\columnwidth}{@{}lXX@{}}
\toprule
Object & Primal location & Dual location\\
\midrule
Qubit & Triangular face & Edge\\
$A_t$ & Tetrahedron & Vertex\\
$B_e$ & Edge & Plaquette\\
\bottomrule
\end{tabularx}
\caption{Lattice conventions. Negative $B_e$ signs form an even primal edge graph with zero total homology. The qubits are bosonic; point excitations have fermionic exchange statistics.}\label{tab:lattice}
\end{table}

The group $\cS$ generated by the physical checks has rank $N-3$. Every admissible full-check sector has dimension eight. Its magnetic syndrome is an even edge chain in $\operatorname{im}\partial_2$: its \emph{total} homology vanishes, although individual components may wind. We never add logical generators to the physical twirl.

For the explicit constants, take arbitrary on-site Hermitian fields
\begin{equation}\label{eq:field}
 V=\sum_i v_i,\qquad \norm{v_i}\leq\lambda,\qquad
 \rho_{\beta,V}=\frac{e^{-\beta(H_0+V)}}{\Tr e^{-\beta(H_0+V)}}.
\end{equation}
The fields can vary with position and need not commute with $H_0$. Write $v_i=c_i\I+v_i^0$, where $c_i=\tfrac12\operatorname{tr}_i(v_i)$ uses the local one-qubit trace. Then $\norm{v_i^0}\leq\lambda$, and the scalar sum cancels from normalized states. All refined activities use $V_0=\sum_i v_i^0$.

\subsection[The preparation class and a common witness]{The preparation class\\and a common witness}
For $\ell\geq0$, let $\cF_\ell$ be the convex hull of physical reductions of states $U\ket{0}$ prepared from bosonic product states, including arbitrary locally attached bosonic ancillas, where both $U$ and $U^\dagger$ have causal radius at most $\ell$ in the coordinate metric. The convex hull allows shared classical randomness, as in stochastic local-channel descriptions of mixed-state entanglement~\cite{lessa2025}; the precise resource used here is the two-sided causal-radius bound just specified. Causal radius means that conjugating an operator supported on a region enlarges its support by at most that radius; this is imposed in both directions. Gate count and the time to compute a block correction are not part of this resource measure. This class is stable under on-site unitaries. Physical fermionic ancillary resources and unrestricted adaptive preparation are outside the definition.

For integer $r\geq8$, let $W_r$ be the magnetic-check projector accepting precisely when every connected occupied magnetic component has fewer than $r$ edges. It is defined from $H_0$ and $r$ and is independent of $V$. Write $\Dtr(\rho,\sigma)=\tfrac12\norm{\rho-\sigma}_1$.

The analytic application uses a common local check algebra below the injectivity scale (Lemma~\ref{lem:local-algebra}), magnetic-only closed-string relations (Lemma~\ref{lem:local-strings}), and guarded cleanup with a bosonic dilation of causal radius at most $1024r$ (Lemma~\ref{lem:cleanup}). Their written proofs and the resulting local overlap and packing estimates are given in Appendices~\ref{app:model} and~\ref{app:anomaly}. The formal-verification boundary is recorded separately in Appendix~\ref{app:verification}.

\subsection{The conclusion before the constants}
At each fixed finite $\beta$ with $2\beta J_m>\log13$, the criterion below has a nonempty on-site field interval independent of volume. Within that interval, a single family of projectors $W_r$ distinguishes all the allowed Gibbs states from $\cF_{\ell(L)}$ whenever $\ell(L)=o(L)$. The cutoff grows as $r=O(\log L)$, whereas the field strength and temperature are held fixed. This is the thermal entanglement statement proved here. In the measurement application of Section~\ref{sec:masks}, $\ell$ and $r$ are instead fixed before $L$ is increased.

The sufficient contour threshold has a direct meaning: $2J_m$ is the energy cost per occupied magnetic edge, and $\log13$ is the walk-counting entropy on the degree-$14$ primal graph. Their difference $\delta_T$ is a proof margin, not a determined critical temperature.

The four terms in the distance bound have different origins: logical-block remainder, large null-homologous magnetic components, winding components, and overlap with the preparation class. Keeping these errors separate explains which limit is being taken.

\subsection{An explicit on-site criterion}
Fix $L\geq256$, $\beta>0$, and $\eta>0$, and define
\begin{equation}\label{eq:constants}
\begin{gathered}
 \delta_T=2\beta J_m-\log13>0,\qquad h_*=2J_e+7J_m,\\
 b_{\rm ov}=8748,\qquad K_{\mathrm{fill}}=1411788,\qquad m_0=\lfloor L/64\rfloor,\\
 q=\beta\lambda e^{2\beta h_*},\quad
 u=e^q-1,\quad v=e^q-1-q,\\
 a_u=e^{2+\eta}b_{\rm ov}u,\qquad a_v=e^{2+\eta}b_{\rm ov}v,\\
 \Qf=e^{1+\eta}
 \left[v(1+a_v+a_v^2)+\frac{u a_u^3}{1-a_u}\right],\\
 S_3(\eta)=\sum_{m\geq1}(m+1)^3e^{-\eta m}.
\end{gathered}
\end{equation}
Here $b_{\rm ov}$ bounds a closed neighborhood in the perturbation-label graph, $K_{\mathrm{fill}}$ counts possible filled-support anchors, and $m_0$ is the short-activity cutoff. The dimensionless variables $q,u,v,a_u,a_v$ organize the activity sum. They are unrelated to the physical check labels $A_t,B_e$. Define also
\begin{equation}\label{eq:tails}
\begin{aligned}
 \nu_L&=N\Qf e^{-\eta m_0},& t_L&=e^{\nu_L}-1,\\
 \hfun(t)&=\frac{t}{1+\sqrt{1-t^2}},& \tau_0&=\delta_T/2,\\
 \mathcal A_L(x)&=\frac{14}{13}\,
       \frac{L^3e^{-\tau_0x}}{1-e^{-\tau_0}},&
 T_L&=\sum_{j=2}^4\mathcal A_L(L)^j .
\end{aligned}
\end{equation}

\begin{theorem}[Analytic thermal witness criterion]\label{thm:physical}
For the specified model, using the geometric statements proved in Lemmas~\ref{lem:local-algebra}--\ref{lem:packed}, suppose
\begin{equation}\label{eq:criterion}
\begin{gathered}
 a_u<1,\qquad b_{\rm ov}\Qf\leq1,\\
 K_{\mathrm{fill}}\Qf S_3(\eta)\leq\delta_T/4,\qquad t_L<1.
\end{gathered}
\end{equation}
For $r\geq8$, $L\geq64r$, and
$L\geq100s$, where $s=\ell+1024r+8$, put
$M=\lfloor L/(50s)\rfloor^3$. Then every field in \eqref{eq:field} obeys
\begin{equation}\label{eq:witness-main}
\begin{aligned}
 \Tr(W_r\rho_{\beta,V})
   &\geq1-\hfun(t_L)-\mathcal A_L(r)-T_L,\\
 \sup_{\omega\in\cF_\ell}\Tr(W_r\omega)
   &\leq e^{-10^{-4}M}.
\end{aligned}
\end{equation}
Consequently,
\begin{equation}\label{eq:distance-main}
\begin{split}
 \inf_{\omega\in\cF_\ell}\Dtr(\rho_{\beta,V},\omega)
 \geq 1-\hfun(t_L)-\mathcal A_L(r)-T_L\\
 \hspace{7em}-e^{-10^{-4}M}.
\end{split}
\end{equation}
\end{theorem}

Fix $\beta,\eta,\lambda$ satisfying the first three, size-independent inequalities in \eqref{eq:criterion}, and take $r=c\log L$ with $c>3/\tau_0$, rounded upward. Then $t_L<1$ for all sufficiently large $L$. For every $\ell(L)=o(L)$, the right side of \eqref{eq:distance-main} tends to one. The witness is common throughout the field ball, so the same inequalities hold after arbitrary classical averaging of its Gibbs states. The field window depends on the fixed temperature through $q=\beta\lambda e^{2\beta h_*}$; it is not uniform as $\beta\to\infty$. This is a separation from the specified preparation class. It neither constructs an inverse thermal channel nor asserts a storage lifetime.

The general averaging theorem in the next section also admits bounded-range, multi-site Hermitian terms with bounded local label density. Their enlarged-support, filling, and incidence constants must be evaluated for that range. The numerical constants in \eqref{eq:constants} and the four-site cancellation are specific to the on-site class.

\section[Normalized quantum syndrome averaging]{Normalized quantum\\syndrome averaging}\label{sec:averaging}
\subsection{The invariant algebra retains logical blocks}
Let $\cS$ be any commuting Pauli group not containing $-\I$. Define
\begin{equation}\label{eq:twirl}
 \cT(X)=\frac1{|\cS|}\sum_{g\in\cS}gXg^\dagger,\qquad
 \cA=\spanop\cS,\qquad \cM=\cS'.
\end{equation}
The range of $\cT$ is $\cM$, and $\cA$ is its center. Averaging removes coherence between distinct syndromes but leaves every matrix inside a logical block. It is therefore weaker than dephasing in a complete eigenbasis. In a joint-check decomposition,
$\cM=\bigoplus_s\operatorname{End}(\mathcal H_s)$ and
$\cA=\bigoplus_s\mathbb C\I_{\mathcal H_s}$. Independent random bits on any generating list give the same twirl, including for redundant generators, because all fibers of the bit-to-group map have equal size. Local check dephasings therefore implement the physical average.

For $H_0=-\sum_jJ_jS_j$ and a finite sum $V=\sum_a v_a$, set
\begin{equation}\label{eq:G}
 G=e^{\beta H_0}\cT(e^{-\beta(H_0+V)}).
\end{equation}
The twirled exponential is positive and commutes with the central operator $H_0$. Thus $G$ is positive definite in $\cM$. The object compared below is
$\tau=\cT(\rho_{\beta,V})$, not the original state for arbitrary observables.

\subsection{Actual finite activities}\label{sec:activities}
Let $X_a=\supp(v_a)$, let $\mathcal N_a$ be the checks meeting $X_a$, and let $Y_a$ be $X_a$ together with their physical supports. Since the reference checks commute, for $0\leq t\leq\beta$,
\begin{equation}\label{eq:imaginary}
\begin{aligned}
 v_a(t)&=e^{tH_0}v_ae^{-tH_0},&
 \supp v_a(t)&\subseteq Y_a,\\
 \norm{v_a(t)}&\leq\norm{v_a}e^{2\beta h_*},&
 h_*&=\max_a\sum_{j\in\mathcal N_a}|J_j|.
\end{aligned}
\end{equation}
A check outside $\mathcal N_a$ commutes with $v_a(t)$ even if it meets $Y_a$. Join labels when their $Y_a$ overlap; a conservative overgraph is allowed. Disconnected components have commuting insertions and disjoint active twirl bits.

For a subset $Q$ of labels, define
\[
 G_Q=e^{\beta H_0}\cT(e^{-\beta(H_0+\sum_{a\in Q}v_a)}).
\]
For connected nonempty $\gamma$, define the actual activity
\begin{equation}\label{eq:mobius}
 \Omega_\gamma=\sum_{Q\subseteq\gamma}
                   (-1)^{|\gamma|-|Q|}G_Q.
\end{equation}
These activities are Hermitian. Equivalently, they sum the twirled Dyson histories whose set of distinct labels is exactly $\gamma$. The finite-volume Dyson series converges absolutely in norm. Interleaving the ordered times of disconnected components partitions their product simplices, and the active-bit averages factor. Consequently
\begin{equation}\label{eq:gas}
 G=\sum_{\Gamma\ {\rm compatible}}\ \prod_{\gamma\in\Gamma}\Omega_\gamma .
\end{equation}
Compatibility means disjoint, nonadjacent label sets, including the empty family with product $\I$. Compatible activities commute. Incompatible activities may not.

For fixed multiplicities $n_a\geq1$, the sum over label orderings cancels the total simplex factorial, leaving
$\prod_a q_a^{n_a}/n_a!$, where
$q_a=\beta\norm{v_a}e^{2\beta h_*}$. Therefore
\begin{equation}\label{eq:generic-activity}
 \norm{\Omega_\gamma}\leq\prod_{a\in\gamma}(e^{q_a}-1).
\end{equation}
Subset inclusion--exclusion and the repeated-label majorant also occur in the scalar quantum-partition construction of Mann and Minko~\cite[Sec.~IV.C, Lemmas~22--24]{mann2024}. Here the activities retain the untraced logical blocks and their interaction-picture evolution.

This estimate keeps repeated insertions and the full noncommuting time order. Replacing the Dyson exponential by $e^{-\beta V}$ would invalidate the construction.

\subsection[Short central activities and long matrix activities]{Short central activities\\and long matrix activities}
Assume that for $|\gamma|<m_0$, every invariant Pauli supported in
$\bigcup_{a\in\gamma}Y_a$ belongs to one common nearby generator algebra
$\cA_{I_\gamma}$. It follows that $\Omega_\gamma\in\cA_{I_\gamma}\subset\cA$.
Using a Pauli expansion to establish algebra membership introduces no coefficient $\ell^1$ penalty: the activity remains the same operator with the same norm.

Let $b_{\rm ov}$ bound the size of a closed neighborhood in the label graph. Suppose a rooted majorant $Q_\eta$ satisfies
\begin{equation}\label{eq:rooted}
 \sup_a\sum_{\gamma\ni a}\norm{\Omega_\gamma}
                 e^{(1+\eta)|\gamma|}\leq Q_\eta,\qquad b_{\rm ov}Q_\eta\leq1.
\end{equation}
Only the central activities with $|\gamma|<m_0$ are put into the short partition operator $Z_{\rm s}$. The hard-core cluster theorem~\cite{kotecky1986,fernandez2007} then gives a central Hermitian logarithm
\begin{equation}\label{eq:cluster}
\begin{gathered}
 Z_{\rm s}=\exp\!\left(\sum_{\mathcal C}\Phi_{\mathcal C}\right)>0,\\
 \sum_{\mathcal C:\,a\in\cup\mathcal C}
       \norm{\Phi_{\mathcal C}}e^{\eta M(\mathcal C)}
       \leq Q_\eta .
\end{gathered}
\end{equation}
Here $M(\mathcal C)$ is the sum of species sizes with repetitions. The same conclusion holds when any subset of short species is deleted. The logarithm is the branch continued from zero coupling; no logarithm expansion for the full noncommutative gas is invoked.

For a compatible long family $\Gamma_{\rm l}$, let
$Z_{\rm s}(\Gamma_{\rm l})$ retain only short species compatible with it. Every deleted logarithm cluster meets the union of the closed label neighborhoods of $\Gamma_{\rm l}$, a root set of size at most
$b_{\rm ov}\sum_{\gamma\in\Gamma_{\rm l}}|\gamma|$. The rooted estimate therefore gives
\begin{equation}\label{eq:deleted}
 \norm{\log Z_{\rm s}(\Gamma_{\rm l})-\log Z_{\rm s}}
 \leq b_{\rm ov}Q_\eta\sum_{\gamma\in\Gamma_{\rm l}}|\gamma|.
\end{equation}
Centrality permits exponentiating this estimate. Grouping \emph{the exact gas} \eqref{eq:gas} by its long family, taking norms, and only then dropping compatibility gives
\begin{equation}\label{eq:relative}
\begin{aligned}
 \norm{Z_{\rm s}^{-1}G-\I}
 &\leq e^\nu-1\leq t,\\
 \nu&=\sum_{|\gamma|\geq m_0}\norm{\Omega_\gamma}e^{|\gamma|}
 \leq n Q_\eta e^{-\eta m_0},\\
 t&:=\exp\!\bigl(nQ_\eta e^{-\eta m_0}\bigr)-1.
\end{aligned}
\end{equation}
where $n$ is the number of labels. No incompatible matrices are multiplied together in the original expansion; the final overcount is scalar.

\begin{theorem}[Quantum syndrome averaging with uniform normalization]\label{thm:normalization}
Fix $\beta>0$. Let $H_0$ be a finite commuting-Pauli Hamiltonian with physical group $\cS$ not containing $-\I$, and let $V=\sum_a v_a$, with every $v_a$ Hermitian. Write $G=e^{\beta H_0}\cT(e^{-\beta(H_0+V)})$ and $\tau=\cT(\rho_{\beta,V})$. Form the enlarged-support graph of Section~\ref{sec:activities} and the actual connected activities \eqref{eq:mobius}. Let $n$ be its number of labels and $b_{\rm ov}$ an upper bound on its maximum closed-neighborhood size. Assume that, for some $m_0\geq1$ and $\eta>0$,
\begin{enumerate}
\item every activity with $|\gamma|<m_0$ belongs to a specified local check algebra $\cA_{I_\gamma}\subset\cA$;
\item the rooted bound \eqref{eq:rooted} holds with $b_{\rm ov}Q_\eta\leq1$.
\end{enumerate}
Then the exact compatible-family expansion \eqref{eq:gas} has a positive central short partition operator $Z_{\rm s}$, its logarithm satisfies \eqref{eq:cluster}, and
\[
 \norm{Z_{\rm s}^{-1}G-\I}\leq t,
 \qquad t=\exp\!\bigl(nQ_\eta e^{-\eta m_0}\bigr)-1.
\]
If $t<1$, define
\begin{equation}\label{eq:sigma}
 \sigma=\frac{e^{-\beta H_0}Z_{\rm s}}
                   {\Tr(e^{-\beta H_0}Z_{\rm s})}.
\end{equation}
Then
\begin{equation}\label{eq:normalization}
 \Dtr(\tau,\sigma)\leq\hfun(t),\qquad
 \Dtr\bigl(\tau(\cdot\mid s),\I_{\mathcal H_s}/d_s\bigr)
          \leq\hfun(t)
\end{equation}
for every nonzero check sector, with $d_s=\dim\mathcal H_s$ and $\hfun(t)=t/(1+\sqrt{1-t^2})$. If a fixed check can occur in a mass-$m$ filled cluster only for at most $K_{\mathrm{fill}}(m+1)^3$ possible anchors, then the effective central interaction $f_{\mathcal C}=-\Phi_{\mathcal C}/\beta$ also satisfies
\[
 \sup_j\sum_{\mathcal C:j\in I_{\mathcal C}}\norm{f_{\mathcal C}}
 \leq K_{\mathrm{fill}}Q_\eta S_3(\eta)/\beta.
\]
Here $I_{\mathcal C}$ is the union of the individual species fills, and $S_3(\eta)=\sum_{m\geq1}(m+1)^3e^{-\eta m}$.
\end{theorem}

\begin{proof}
The support and active-bit factorization in Section~\ref{sec:activities} gives \eqref{eq:gas}. The central short-gas cluster argument and the compatible-long-family estimate above give \eqref{eq:cluster} and \eqref{eq:relative}; their assumptions are precisely the two stated bounds. It remains to control normalization. Write $R=Z_{\rm s}^{-1}G-\I$. It is Hermitian, commutes with the central reference, and satisfies $-t\I\leq R\leq t\I$. Hence
$\tau=\sigma(\I+R)/(1+\Tr\sigma R)$.
If $t=0$, then $R=0$ and both conclusions are exact. Assume $0<t<1$ for the remaining calculation.
Diagonalize within the scalar blocks of $\sigma$. If
$x\in[a,b]=[1-t,1+t]$ and $\mu$ is its reference-weighted mean, convexity bounds the half-trace distance $(2\mu)^{-1}\E|x-\mu|$ by
$(\mu-a)(b-\mu)/[\mu(b-a)]$.
The maximum occurs at $\mu=\sqrt{ab}$ and equals
$(\sqrt b-\sqrt a)/(\sqrt b+\sqrt a)=\hfun(t)$.
In a sector, the same argument starts with the scalar reference
$\I/d_s$ and the compressed $R_s$. No division by the sector's global probability occurs. The final locality conclusion follows by summing the same rooted cluster estimate over the permitted anchors, as detailed in Section~\ref{sec:check-locality}.
\end{proof}

The mechanism is transparent in a sector decomposition $\sigma=\bigoplus_s p_s\I_{\mathcal H_s}/d_s$. The same factor $p_s$ occurs in the unnormalized numerator and denominator of the conditional state and cancels; the remaining bound depends only on the compressed relative error $R_s$. An unconditional additive trace-distance estimate alone would not have this property.

The normalization conversion is a specialization of known projective-metric distinguishability bounds~\cite{reeb2011}. Its use here is the relative matrix control that remains available for every physical logical block.

\subsection{Locality in check variables}\label{sec:check-locality}
Fill every short species separately and set
$I_{\mathcal C}=\bigcup_{\gamma\in\mathcal C}I_\gamma$.
Even a winding logarithm cluster belongs to the algebra generated by this union; it need not fit in one contractible region. Suppose a fixed check can belong to the filled support of a mass-$m$ cluster only for at most $K_{\mathrm{fill}}(m+1)^3$ possible label anchors. Then the effective central interaction
$f_{\mathcal C}=-\Phi_{\mathcal C}/\beta$ obeys
\begin{equation}\label{eq:incidence}
 \epsH:=\sup_j\sum_{\mathcal C:\,j\in I_{\mathcal C}}
            \norm{f_{\mathcal C}}
 \leq\frac{K_{\mathrm{fill}} Q_\eta S_3(\eta)}{\beta}.
\end{equation}
This is locality in the \emph{chosen checks}, the form needed for a loop-perimeter estimate. It is stronger than merely knowing the physical support of each term.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{averaging_roadmap.pdf}
\caption{The central reduction. Only short central activities enter the scalar cluster theorem. Compatible long families are bounded relative to their restricted short partition. The resulting relative estimate controls normalization both globally and in each logical block; no logarithm of the full noncommutative gas is used.}\label{fig:averaging-roadmap}
\end{figure}

\section{Charge filtering for on-site fields}\label{sec:charge}
\subsection[The relevant support threshold includes stabilizers]{The relevant support threshold\\includes stabilizers}
The check character of a Pauli is the list of its commutation signs with all physical checks. Redundancy among the checks does not affect the character-selection rule: averaging kills every nontrivial character.

\begin{lemma}[Minimum support of an invariant Pauli]\label{lem:weight4}
For the specified Freudenthal model, every nonidentity Pauli commuting with all physical checks has support on at least four faces. Equality is attained by an electric check $A_t$.
\end{lemma}

\begin{proof}
Write a Pauli as $X^xZ^z$. Commutation with the $A_t$ makes the selected faces in $x$ an even subgraph of the tetrahedron dual graph. That graph has no loops or double edges. A triangle in it would give an edge with tetrahedral degree three: three tetrahedra pairwise sharing distinct faces share an edge and would exhaust its cyclic link. Freudenthal edge stars instead have degree four or six. Thus the dual graph has no cycle of length below four, and $x=0$ for a Pauli on at most three faces.

The residual $Z^z$ commutes with all $B_e$ exactly when $\partial_2z=0$. One face has nonzero boundary; two distinct triangles cannot have the same boundary; three triangles have nine edge incidences, which cannot all cancel in pairs. Hence $z=0$. The four-face boundary of a tetrahedron supplies $A_t$.
\end{proof}

This is a minimum-weight statement about \emph{all} invariant Paulis, including stabilizers. It is not the usual logical code distance. General stabilizer-character projection is standard~\cite{gottesman1997}; the useful point is this model's support threshold and its effect on actual quantum histories.

\begin{proposition}[Cancellation before taking norms]\label{prop:cancellation}
For centered fields, any time-ordered history on fewer than four distinct sites that uses one of those sites exactly once has zero physical check twirl. Consequently,
\begin{equation}\label{eq:refined-activity}
 \norm{\Omega_\gamma}\leq
 \begin{cases}
   (e^q-1-q)^{|\gamma|},&1\leq|\gamma|<4,\\
   (e^q-1)^{|\gamma|},&|\gamma|\geq4 .
 \end{cases}
\end{equation}
\end{proposition}

\begin{proof}
The interaction-picture Pauli $e^{tH_0}P_ie^{-tH_0}$ has the same character as $P_i$, because the checks commute with $H_0$. Expand each traceless field into its three Pauli directions, keeping the original ordered site/time list. The character of each word is the character of the corresponding bare Pauli product. A singly used site makes that product nonidentity; its support is on fewer than four sites. Lemma~\ref{lem:weight4} therefore kills every such word. This is an exact zero before any triangle inequality.

For $m<4$, every surviving history uses each of its $m$ sites at least twice. The multiplicity sum is therefore
$\prod_i\sum_{n_i\geq2}q_i^{n_i}/n_i!$.
For $m\geq4$, retain all positive multiplicities. These are the two bounds in \eqref{eq:refined-activity}; the Pauli expansion used to identify zero has not introduced a coefficient-norm penalty.
\end{proof}

The distinction at four sites is necessary. Once on each of the four faces of a tetrahedron, a $Z$ insertion can produce the invariant $A_t$. A universal twice-per-site rule would be false.

\subsection{Microscopic support and the rooted bound}
At most two electric and seven magnetic checks meet a given face. The three edges of the face account for the direct $X$ incidence. In each adjacent tetrahedron the cup term can add at most two further magnetic edge labels. This gives $h_*=2J_e+7J_m$ in \eqref{eq:imaginary}. Enlarged supports lie within coordinate radius two of their face anchors. Joining anchors at distance at most four therefore gives
$b_{\rm ov}\leq12\cdot9^3=8748$.

A connected size-$m$ label set containing a fixed label has at most $(e b_{\rm ov})^{m-1}$ possibilities. Combining this with \eqref{eq:refined-activity} gives exactly
\begin{equation}\label{eq:q4-rooted}
 \sum_{\gamma\ni a}\norm{\Omega_\gamma}e^{(1+\eta)|\gamma|}
 \leq\Qf
\end{equation}
with \eqref{eq:constants}. Thus $b_{\rm ov}\Qf\leq1$ is a direct cluster criterion. An older, more conservative generic smallness condition need not be imposed in addition.

For $m<m_0=\lfloor L/64\rfloor$, a spanning-tree lift fits the enlarged support inside an embedded cubical ball. Relative and absolute (co)homology supply one common local generator algebra. Filling short species individually gives
$K_{\mathrm{fill}}=12\cdot49^3=1411788$ for the incidence bound. The arguments, including periodic seams and winding logarithm clusters, are in Appendix~\ref{app:model}.

Equations~\eqref{eq:relative} and~\eqref{eq:incidence} now apply with $n=N$ and $Q_\eta=\Qf$. In particular,
\begin{equation}\label{eq:margin}
\begin{gathered}
 \epsH\leq K_{\mathrm{fill}}\Qf S_3(\eta)/\beta,\\
 2\beta(J_m-\epsH)\geq\log13+\delta_T/2.
\end{gathered}
\end{equation}
This proves the normalized and corrected-energy inputs to Theorem~\ref{thm:physical}.

\subsection{Quadratic response and its limits}
Effective Gibbs expansions for averaged observables, including their temperature-dependent second-order corrections, are established in Teretenkov's analysis~\cite{teretenkov2022}. The calculation here specializes that mechanism to the physical check characters and supplies the activity majorant for all orders.
Introduce a scale $z$ in $V_0$, and write
$v_i^0=\sum_{p=X,Y,Z}a_{i,p}P_{i,p}$.
Only repeated copies of the same single-site Pauli survive at second order. With
\begin{equation}\label{eq:deltaP}
 \Delta_{i,p}=P_{i,p}H_0P_{i,p}-H_0
       =2\sum_{S_jP_{i,p}=-P_{i,p}S_j}J_jS_j ,
\end{equation}
the coefficient of $z^2$ in $G(z)$, and in its central short logarithm when $m_0\geq4$, is
\begin{equation}\label{eq:secondorder}
\begin{aligned}
 K_2&=\sum_{i,p}a_{i,p}^2F_\beta(\Delta_{i,p}),\\
 F_\beta(x)&=\int_0^\beta(\beta-t)e^{-tx}\,dt\\
 &=\begin{cases}
       (\beta x-1+e^{-\beta x})/x^2,&x\ne0,\\
       \beta^2/2,&x=0 .
    \end{cases}
\end{aligned}
\end{equation}
The effective-Hamiltonian coefficient is $-K_2/\beta$. Although $K_2\geq0$, excitation-energy differences need not change in a favorable direction. The sign alone is not a stability argument.

For fixed graph constants,
\begin{equation}\label{eq:q-asym}
 \Qf=e^{1+\eta}q^2/2+O(q^3+b_{\rm ov}^3q^4).
\end{equation}
The full bound retains the four-site tail; it does not assert the absence of all odd orders or a purely quadratic response at every admissible field. Appendix~\ref{app:envelope} gives a closed sufficient envelope proportional to $\sqrt{\delta_T}$ near the contour-counting margin. That envelope is not a physical critical exponent or an optimal phase boundary.

\begin{figure}[tb]
\centering
\includegraphics[width=\columnwidth]{activity_bound.pdf}
\caption{The sufficient activity estimate in units $J_m=1$, at $\beta J_m=2$, $J_e/J_m=1$, and $\eta=1$. The generic and refined curves use the same microscopic constants. The refined curve retains both the fewer-than-four-site contribution and the four-and-more-site tail. The vertical scale divides all majorants by the sufficient thermal budget $\delta_T/(4K_{\mathrm{fill}}S_3)$, shown as the horizontal line at one; the marked field $8\times10^{-23}$ lies below it. These are analytic majorants, not measured errors or a phase diagram. At the marked field the four-and-more-site tail contributes approximately $99.983\%$ of $Q_4$: $1.033\times10^{-8}$, compared with $1.758\times10^{-12}$ from the one-to-three-site terms. These are evaluations of the retained formula.}\label{fig:activity}
\end{figure}

\section[From loop tension to a quantum witness]{From loop tension\\to a quantum witness}\label{sec:witness}
\subsection{Normalized contour erasure on the torus}
The central reference $\sigma$ is a Gibbs state of
$H_0+\sum_{\mathcal C}f_{\mathcal C}$.
Each full-check syndrome has the same multiplicity eight, so its probability is an ordinary normalized Boltzmann weight with this energy.

Fix a complete occupied magnetic component $\gamma$ of zero homology. A $Z$ membrane with boundary $\gamma$ erases it, preserves all other magnetic signs, and preserves the electric syndrome. For that specified component the map on allowed syndromes is injective. The unperturbed energy decreases by $2J_m|\gamma|$. Only check functions meeting its boundary can change, and \eqref{eq:incidence} bounds their adverse change by $2\epsH|\gamma|$. Hence
\begin{equation}\label{eq:peierls}
 \Pr_\sigma(\gamma\text{ is a component})
 \leq e^{-2\beta(J_m-\epsH)|\gamma|}.
\end{equation}
The statistical comparison counts a perimeter, not the area of its chosen filling membrane.

A connected even $m$-edge graph has an Euler tour. Choosing one deterministically and counting nonbacktracking walks on a degree-$14$ graph bounds the number through a prescribed root by $14\cdot13^{m-1}$. Equations~\eqref{eq:margin} and~\eqref{eq:peierls} therefore give $\mathcal A_L(r)$ for the probability of a large null-homologous component.

An individual winding component cannot be erased this way. Its homology lies in $\F_2^3$, and the sum of all component homologies vanishes. Any nonzero component belongs to a minimal zero-sum group of two, three, or four components: a minimal collection of other vectors summing to its vector is linearly independent and has size at most three. Erase the whole group. Every nonzero-homology component has at least $L$ edges, and counting ordered groups gives $T_L$ in \eqref{eq:tails}. Thus
\begin{equation}\label{eq:thermal}
 1-\Tr(W_r\sigma)\leq\mathcal A_L(r)+T_L.
\end{equation}
The effect $W_r$ is check invariant. Consequently
$\Tr(W_r\rho_{\beta,V})=\Tr(W_r\tau)$, and the normalized comparison adds only $\hfun(t_L)$. No claim about closeness of $\rho_{\beta,V}$ to its twirl is required.

\subsection{Guarded cleanup and the local fermionic obstruction}
\begin{figure*}[t]
\centering\includegraphics[width=\textwidth]{physical_geometry.pdf}
\caption{Local geometry behind the witness. (a) Schematic section of a
cleanup block: all edges incident to a selected vertex are measured, so a
selected occupied component is complete in the global syndrome. A component
crossing the guard is retained. The guard widths are not to scale; the exact
measured and selected domains are those of Appendix~\ref{app:anomaly}.
(b) A linear projection of the existing corridor construction, in units of
$s_0=a+8$: the principal arms join $B$ to $A,C,D$, while the displayed
alternative $A$--$B$ path rises to $z=10$, crosses there, and descends.
Shading shows the $z=0$ sections of the radius-$3s_0$ endpoint cubes.
Apparent distances and crossings in this projection are not used in the
proof; the three-dimensional supports, deformations, and separation bounds
are specified in Appendix~\ref{app:anomaly}. No new geometric constants are
introduced.}
\label{fig:physical-geometry}
\end{figure*}

Figure~\ref{fig:physical-geometry} shows the two local constructions used in this step. Their precise statements are Lemmas~\ref{lem:cleanup}--\ref{lem:packed}.

An eight-layer guarded cleanup $\cC_r$ removes every original magnetic component shorter than $r$ and never grows or moves a surviving component. It measures checks only in guarded local blocks and corrects only complete components certified by that local record. Its dilation retains local bosonic work registers and has causal radius at most $1024r$. If $P_0$ projects onto all $B_e=+1$, then
\begin{equation}\label{eq:cleanup-effect}
 W_r\leq\cC_r^\dagger(P_0).
\end{equation}
This is an operator inequality, valid for coherent inputs. Cleanup is not a postselection on favorable syndrome outcomes. Its causal-radius bound permits unrestricted internal gates within the specified blocks; it is not a constant nearest-neighbor-depth decoder claim.

The local entanglement obstruction uses three deformable Pauli strings with a common endpoint and fermionic exchange sign. The approach follows the deformability and exchange criterion of Li, Lee, and Yoshida~\cite{li2024}. In the present realization, closed local hopping products are magnetic-check products up to a scalar phase, independently of electric signs and of the logical sector. Appendix~\ref{app:anomaly} gives the phase-preserving argument.

For a bosonic unitary preparation of radius $a$, a locally loop-constrained state has product-vacuum overlap at most $1-\epsz$ in a protected box of radius $20(a+8)$, with $\epsz=10^{-4}$. Disjoint boxes at pitch $50(a+8)$ can be projected sequentially. Earlier projections commute with all needed loop constraints in later boxes, so the same deficit holds at every step. This gives a product bound without assuming that the constrained state factorizes between boxes.

Set $a=\ell+1024r$ for the input preparation followed by cleanup. There are $M=\lfloor L/[50(a+8)]\rfloor^3$ boxes in the stated geometric range. Retaining all dilation ancillas, as in the local-channel argument of Zhou et al.~\cite{zhou2025}, and then using convexity gives
\begin{equation}\label{eq:free}
 \sup_{\omega\in\cF_\ell}\Tr(W_r\omega)
 \leq(1-\epsz)^M\leq e^{-\epsz M}.
\end{equation}
Together with \eqref{eq:thermal}, this proves Theorem~\ref{thm:physical}. Only bosonic product ancillas are free in this argument; adding physical fermionic modes changes the anomaly assumption.

\subsection{A conservative nonzero field window}
For $\beta=2$, $J_e=J_m=1$, and $\eta=1$, the retained exact-rational calculation verifies \eqref{eq:criterion}'s size-independent conditions for
\begin{equation}\label{eq:lambda-example}
 0\leq\lambda\leq8\times10^{-23}.
\end{equation}
It gives $a_u<1/2$, $b_{\rm ov}\Qf<1/2$, and $\epsH<0.112$.
Display values are $q\simeq6.898\times10^{-7}$ and
$\Qf\simeq1.033\times10^{-8}$; interval comparisons use rational bounds rather than these rounded numbers.

This is a nonempty sufficient region for arbitrary on-site Hermitian fields. Its severe scale reflects conservative imaginary-time and geometric estimates. It is not a usable hardware tolerance or an estimate of the true phase boundary. Locality nevertheless matters: at large enough $N$, an allowed nonscalar field $\lambda\sum_iZ_i$ has extensive norm $N\lambda$ and does not commute with the magnetic Hamiltonian.

\section[A tolerant measurement at fixed preparation resolution]{A tolerant measurement\\at fixed preparation resolution}\label{sec:masks}
\subsection{What is trusted}
All probabilities in this section refer to one trial, averaged over fresh masks and detector outcomes. Soundness concerns a fixed detector on the current data system, with no initial source--detector correlation and no additional key side channel. Before detection, independently choose a uniform single-qubit Pauli $p_i$ at every site and physically apply it. The detector's raw report is fixed before key-dependent unmasking and covariant repair. A bookkeeping Pauli frame is not this operation.

Measurement randomization is an established way to obtain stochastic descriptions of general measurement noise; see Beale and Wallman~\cite{beale2023}, particularly their subsystem and higher-rank stabilizer measurements. Here we use the terminal reporting POVM and its syndrome covariance. With ideal masks, full Pauli averaging turns any fixed joint reporting POVM, after unmasking and repair, into a convex mixture of Pauli-conjugated effects for any diagonal predicate on valid syndromes. The kernel of the syndrome-shift map must also be averaged; it removes logical-block dependence. Appendix~\ref{app:mask} supplies the argument. Since on-site Paulis preserve $\cF_\ell$, every free-source bound for the predicate transfers to this detector. The detector can be nonlocal and inaccurate. This one-sided statement supplies no target acceptance guarantee for a detector that simply rejects.

We allow the actual local mask to be
$\mathcal E_{i,p_i}\circ\Ad_{p_i}$, with
\begin{equation}\label{eq:mask-model}
 \tfrac12\norm{\mathcal E_{i,p_i}-\id}_\diamond
       \leq\varepsilon_i .
\end{equation}
Each $\mathcal E_{i,p_i}$ is a completely positive trace-preserving map. For each full key $P=\bigotimes_i p_i$, the implemented mask channel is exactly $\bigotimes_i(\mathcal E_{i,p_i}\circ\Ad_{p_i})$. Each residual depends only on its own site's key. The residual maps have independent fresh environments inaccessible to the detector. A shared mask bath or leaked key is not included. Related trusted-input loopholes are analyzed by Sen et al.~\cite{sen2021}. Here the trusted operations are the physical masks, and the error assumption is a worst-case diamond-norm bound; measured average infidelity does not establish it. The detector receives no classical mask key before committing its report.

\subsection{A local predicate with a joint free-source bound}
Cong et al.'s Theorem 2 already relates residual local stabilizer deficits after trusted local correction to a finite-resolution preparation witness~\cite{cong2024}. The present application requires, in addition, the joint subset estimate below and the stated mask/detector model; those assumptions specify its scope.
Keep $r,\ell,s,M$ from Theorem~\ref{thm:physical}. For each packed box $j$, let $\Pi_j$ require all magnetic checks with both endpoints in its radius-$12s$ cube to be positive after cleanup. Define $E_j=\cC_r^\dagger(\Pi_j)$. Guarded cleanup induces a deterministic syndrome map $F_r$, so its dual is multiplicative on magnetic-check functions:
\begin{equation}\label{eq:pullback}
 \cC_r^\dagger\!\left(\prod_{j\in J}\Pi_j\right)
       =\prod_{j\in J}E_j .
\end{equation}
Thus the $E_j$ are commuting diagonal projectors. Multiplicativity is a property of this syndrome map, not of general quantum channels.

For every subset $J$ of patches, the same local-anomaly and sequential-projection argument used above gives
\begin{equation}\label{eq:subset}
 \Tr\!\left(\omega\prod_{j\in J}E_j\right)
       \leq(1-\epsz)^{|J|},\qquad \omega\in\cF_\ell .
\end{equation}
Lemma~\ref{lem:packed} establishes this selected-subset statement by showing that the local overlap deficit survives every previous regional vacuum projection. Single-patch bounds would not suffice: a perfectly correlated set of good-patch indicators can have all the right marginals and violate \eqref{eq:subset}.

Let $W_\theta$ accept at most $\lfloor\theta M\rfloor$ bad patches, with
\begin{equation}\label{eq:theta}
 \theta=1/20000,\qquad \alpha_0=3/200000 .
\end{equation}
For the good-patch indicators $Y_j$, expanding $z^{\sum_jY_j}$ at $z\geq1$ and using \eqref{eq:subset} gives
$\E z^{\sum_jY_j}\leq[1+(1-\epsz)(z-1)]^M$.
At $z=2$, using $\log2<0.7$,
\begin{equation}\label{eq:tolerant-free}
 \Tr(W_\theta\omega)
 \leq2^{\theta M}(1-\epsz/2)^M\leq e^{-\alpha_0M}.
\end{equation}
The concentration step is standard subset-moment reasoning~\cite{impagliazzo2010}; the required joint premise is the model-specific part.

\begin{theorem}[Paired bounds for the same faulty masks]\label{thm:masked}
Assume the physical and geometric conditions above and the mask model \eqref{eq:mask-model}. Let $p_{\rm false}$ denote the supremum of the one-trial acceptance probability over $\omega\in\cF_\ell$. For every allowed fixed detector,
\begin{equation}\label{eq:false}
 p_{\rm false}\leq
 \min\left\{1,\ e^{-\alpha_0M}
                  \prod_i(1+4\varepsilon_i)\right\}.
\end{equation}
For an honest ideal magnetic-syndrome detector, under the \emph{same} faulty masks and uniform $\varepsilon_i\leq\varepsilon$,
\begin{equation}\label{eq:honest}
 p_{\rm honest}\geq
 \max\left\{0,\ 1-
  \frac{b_{\rm th}+T_L+\hfun(t_L)+d_{\rm patch}\varepsilon}{\theta}
       \right\},
\end{equation}
where
\begin{equation}\label{eq:patch-counts}
\begin{aligned}
 v_{\rm patch}&=(50s)^3,& d_{\rm patch}&=12(50s)^3,\\
 b_{\rm th}&=\frac{14}{13}\,
 \frac{v_{\rm patch}e^{-\tau_0r}}{1-e^{-\tau_0}} .
\end{aligned}
\end{equation}
\end{theorem}

\begin{proof}
In the unnormalized Choi convention, \eqref{eq:mask-model} gives a common completely positive upper cover
\begin{equation}\label{eq:cover}
 \mathcal E_{i,p_i}\leq_{\rm CP}
       (1+4\varepsilon_i)\Gamma_i,\quad
 \Gamma_i=\frac{\id+4\varepsilon_i\mathrm{Depol}}
                        {1+4\varepsilon_i}.
\end{equation}
The $\Gamma_i$ are channels independent of the key. Tensoring the covers and absorbing the comparison channels into one fixed detector reduces soundness to \eqref{eq:tolerant-free}. Appendix~\ref{app:mask} gives the elementary Choi-order argument; related common-channel upper bounds appear in channel-discrimination duality~\cite{jencova2016}.

For the honest detector, classical syndrome unmasking is equivalent in acceptance probabilities to conjugating the premeasurement state by the inverse physical mask. Averaging the keys therefore gives the product channel
\[
 \overline\Lambda_i=\tfrac14\sum_{p_i}
     \Ad_{p_i^\dagger}\mathcal E_{i,p_i}\Ad_{p_i},
 \qquad \tfrac12\norm{\overline\Lambda_i-\id}_\diamond
          \leq\varepsilon_i .
\]
This identity holds on the original coherent Gibbs state. Each $E_j$ is supported on at most $d_{\rm patch}$ sites, so a local diamond-norm hybrid bounds its expectation change by
$\sum_{i\in\supp E_j}\varepsilon_i$.
Let $\overline B=M^{-1}\sum_j(\I-E_j)$.
Only the unnoised effect $\overline B$, which is magnetic-check invariant, is transferred through the normalized reference comparison. A bad cleaned patch meets an original component of length at least $r$. Rooting the contour estimate at its at most $v_{\rm patch}$ tested vertices gives $b_{\rm th}$; winding components add $T_L$.
Thus the mean bad-patch density is at most
$b_{\rm th}+T_L+\hfun(t_L)+d_{\rm patch}\varepsilon$.
Markov's inequality gives \eqref{eq:honest}.
\end{proof}

The order in this proof matters. Arbitrary key-dependent coherent errors do not commute with $\cT$. Substituting the twirled input into the noisy experiment would assert more than the argument proves.

\subsection{The scale of the conclusion}
Since $L\geq100s$, $N/M\leq12{,}000{,}000s^3$. Therefore
\begin{equation}\label{eq:fixed-resolution}
 \varepsilon\leq\frac{\alpha_0}{96{,}000{,}000s^3}
 \quad\Longrightarrow\quad
 p_{\rm false}\leq e^{-\alpha_0M/2}.
\end{equation}
For each fixed finite $\ell$, choose a sufficiently large \emph{fixed} $r$ so that $b_{\rm th}<\theta/16$, and then a positive $\varepsilon$ satisfying \eqref{eq:fixed-resolution}. The remaining finite-size thermal terms vanish as $L$ grows, while
$d_{\rm patch}\varepsilon/\theta\leq3/640$.
Hence honest acceptance exceeds, for example, $3/4$ for all sufficiently large $L$, whereas false acceptance decays exponentially in $L^3$.

The tolerance depends on the tested resolution through $s^{-3}$. Keeping $\varepsilon>0$ fixed while letting the certified preparation radius diverge is unresolved by this result.

Appendix~\ref{app:certificate} retains a fully specified arithmetic example, including an extensive total perturbation and a regime where a global additive mask-error bound would be vacuous. It illustrates the locality of the estimates, not an experimentally realistic tolerance. The bounds above concern one trial; a repeated-trial confidence statement would require its own sampling assumptions.

\section{Discussion and scope}\label{sec:verification}
The useful output of quantum syndrome averaging is a local central reference together with relative control of the logical-block remainder. Centrality allows the classical cluster theorem to act on the short species, while the compatible-family expansion keeps the long matrix activities in their original order. Normalization is then uniform even in rare syndrome sectors. In the fermionic toric code, this converts a small local Hamiltonian perturbation into a controlled correction to the magnetic-loop energy.

The physical conclusion is stability of a common preparation witness at each fixed finite inverse temperature in the stated sufficient region. It includes arbitrary position-dependent on-site Hermitian fields and their classical mixtures. The small-support character rule improves the weak-field estimate, but the four-site tail controls the explicit finite example. The current constants demonstrate a nonempty volume-independent region; determining a realistic or optimal threshold requires sharper estimates.

Two different limits should be kept distinct. Thermal separation from $\cF_{\ell(L)}$ permits $\ell(L)=o(L)$ and uses $r=O(\log L)$. The faulty-mask measurement has positive volume-independent tolerance after the preparation radius and cutoff have been fixed; its sufficient tolerance scales as $(\ell+1024r+8)^{-3}$. Fixed positive mask error at an unbounded certified radius remains open. The argument also does not supply a perturbation window uniform as $\beta\to\infty$, reversible channel equivalence of phases, a memory lifetime, or a bound against unrestricted adaptive preparation.

\paragraph{Evidence and reproducibility.}
The written proofs establish the analytic and geometric implications used here. Accepted Lean evidence covers a conditional finite-matrix and connected-gas core, normalization, and specified ordered-history cancellations. Dyson estimates, quantitative cluster convergence, the lattice constructions, contour counting, and measurement guarantees are outside that formal scope; their written arguments are not replaced by the formal certificate. Appendix~\ref{app:verification} gives the coverage table and reproducible finite controls. No new Lean build was performed in preparing this revision.

\section*{Author contributions and AI assistance}\label{sec:methods}
Mark Gladden conceived and directed AbPh through EQP AI, engineered its prototype orchestration and research controls, and supervised the research and manuscript. AI systems, including OpenAI models, contributed substantively to hypotheses, derivations, proof drafts, code, literature comparison, criticism, formalization, and writing. Narrative catalysts guided exploration and are not scientific evidence. The author retains responsibility for the claims and presentation. Historical internal criticism and a blind assessment of the Original--DRE4 prefix are documented in the supplied record; they are not external human review of this article.

\section*{Acknowledgments and availability}
We acknowledge the cited authors and the developers of Lean and mathlib. The accompanying package contains editable sources, the retained analytic derivations, formal evidence, finite-check code, comparison-source versions, and deferred findings. A permanent public archive citation has not yet been assigned. The comparison manuscripts, including locally retrieved additions, are accompanied by original URLs and version records. The historical dependency-lock limitation is stated in Appendix~\ref{app:verification}.

\clearpage\onecolumn
\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\counterwithin*{equation}{section}
\section{Cochain realization, logical multiplicity, and local fillings}\label{app:model}
\subsection{Check phases and the torus code}
The lattice and cup convention are \eqref{eq:cup}--\eqref{eq:model}. Write $X^xZ^z$ in that order. For an edge cochain $\lambda$, the closed-manifold cup identities give
\begin{equation}\label{eq:magnetic-product}
 \prod_e B_e^{\lambda(e)}
 =(-1)^{\int\lambda\smile\delta\lambda}
          X^{\delta\lambda}Z^{C^{\mathsf T}\delta\lambda}.
\end{equation}
Indeed, with $\mathcal Q(\lambda)=\int\lambda\smile\delta\lambda$, its polarization is
$\mathcal Q(\lambda+\mu)+\mathcal Q(\lambda)+\mathcal Q(\mu)
 =(\delta\lambda)^{\mathsf T}C\,\delta\mu$.
For an elementary edge cochain $\mathcal Q(e)=0$. On exact two-cochains the bilinear form is symmetric and alternating, giving Hermiticity and mutual commutation of the magnetic checks. Electric--magnetic commutation follows from $\delta_2\delta_1=0$.

If $\delta\lambda=0$, the phase in \eqref{eq:magnetic-product} is also zero. Thus every magnetic relation is $+\I$, and a magnetic product with zero $X$ vector is the identity. Electric products are pure $Z$ with no phases. These facts exclude a mixed relation equal to $-\I$.

The Betti numbers of the torus give
\begin{equation}\label{eq:ranks}
 \rank\delta_1=6L^3-2,\qquad
 \rank\delta_2=6L^3-1,\qquad
 \rank\cS=12L^3-3.
\end{equation}
The two ranks add because the magnetic group has no nonidentity pure-$Z$ element. Each consistent full syndrome therefore has dimension $2^3=8$. Magnetic signs must be orthogonal to $\ker\delta_1$, equivalently they are in $\operatorname{im}\partial_2$. This is the combination of evenness and zero total homology. The only electric relation is total parity, and electric and magnetic syndrome constraints are independent. Their \emph{probabilities} need not factor after perturbation.

A membrane $Z^\Sigma$ flips exactly the magnetic checks in $\partial\Sigma$ and preserves all electric checks. This proves the syndrome erasure used in the contour comparison; the probability argument requires only that the selected whole union bounds.

\subsection{One common local check algebra}
\begin{lemma}[Common local invariant algebra]\label{lem:local-algebra}
Let $L\geq256$ and let $\gamma$ be a set of $1\leq m<\lfloor L/64\rfloor$ on-site labels connected in the distance-four anchor overgraph. Every invariant operator supported in its enlarged support belongs to one common algebra generated by physical checks in an injective cubical ball. The check set can be chosen within radius $12m$ of a label anchor, independently of the syndrome and logical sector.
\end{lemma}
\begin{proof}
For a connected set of $m$ on-site labels, the distance-four overgraph is contained in the conservative distance-eight graph used for filling. Lift a spanning tree to the infinite triangulation. The enlarged support lies within radius $8m$ of a chosen root. Let $D$ be the triangulated cubical ball of radius $8m+4$. For $m<m_0=\lfloor L/64\rfloor$ and $L\geq256$, it injects into the torus and has a collar outside the support. This is a specified PL three-ball, not an assumption that an arbitrary graph ball is contractible.

Take an invariant Pauli $P=X^xZ^z$ in that interior. Commutation with all $A_t$ gives $\delta_2x=0$. Treating $x$ as a relative cochain,
$H^2(D,\partial D;\F_2)=0$ supplies
$\lambda\in C^1(D,\partial D)$ with $\delta\lambda=x$.
The corresponding $B_e$ have full support in $D$. Removing their product leaves, up to phase, $Z^{z'}$ with
$z'=z+C^{\mathsf T}x$. It remains local because $C$ is local.
Commutation with every $B_e$ gives $\partial_2z'=0$, and
$H_2(D;\F_2)=0$ supplies a tetrahedron filling. Electric checks then generate the residual.

The same check set in $D$ works for every invariant Pauli with the stated support. Thus every invariant operator there belongs to the same finite-dimensional check algebra, in every syndrome and logical sector. This common-algebra statement is what permits a uniform operator-norm treatment of short activities. The defining ball has radius $8m+4\leq12m$.
\end{proof}

The fill has radius at most $12m$. A logarithm cluster of total mass $M$ has a connected label union; its anchors can be bounded within radius $8M$ of a chosen anchor. Taking the union of the individual fills bounds all used check anchors within radius $24M$, with slack for anchor choices. For a fixed check, the number of possible label anchors is at most
\begin{equation}\label{eq:Kb}
 12(48M+1)^3\leq12\cdot49^3(M+1)^3.
\end{equation}
Periodic distance only reduces this count. A winding cluster is handled by its individual short-species fills; it is never filled as a single ball.

\subsection{The generic bounded-range extension}
Fix a grouped decomposition $V=\sum_av_a$ into Hermitian terms of bounded range, with $\norm{v_a}\leq\lambda$ and a bounded number of labels near each site. The same construction has finite enlarged-support overlap $b_R$, imaginary-time constant $h_R$, filling incidence $K_R$, and injectivity cutoff $m_0(L)\geq c_RL-O(1)$, all independent of volume. The generic activity estimate gives
\begin{equation}\label{eq:generic-Q}
 Q_\eta=\frac{e^{1+\eta}u}{1-e^{2+\eta}b_Ru},
 \qquad u=e^{\beta\lambda e^{2\beta h_R}}-1.
\end{equation}
A conservative retained sufficient choice is
\begin{equation}\label{eq:generic-lambda}
\begin{aligned}
 u_*&=\min\left\{\frac{e^{-\eta}}{200b_R},
          \frac{\delta_T}{8K_Re^{1+\eta}S_3(\eta)}\right\},\\
 \lambda_c&=\frac{e^{-2\beta h_R}}{\beta}\log(1+u_*).
\end{aligned}
\end{equation}
For $\lambda<\lambda_c$, the rooted criterion and a positive contour margin hold; the relative error vanishes with volume. The same anomaly/cleanup witness then gives the asymptotic separation. This is the retained bounded-range result in symbolic geometric constants. The on-site value \eqref{eq:lambda-example} and the cancellation in Proposition~\ref{prop:cancellation} are not assigned to multi-site terms.

\section{Guarded cleanup and the local overlap proof}\label{app:anomaly}
\subsection{Eight guarded layers}
\begin{lemma}[Guarded cleanup]\label{lem:cleanup}
For $r\geq8$ and $L\geq64r$, there is a channel $\cC_r$ removing every original magnetic component shorter than $r$, without growing or moving any surviving component. It has a product-bosonic-ancilla unitary dilation of causal radius at most $1024r$ in both directions. Its action on magnetic syndromes is deterministic, its dual is multiplicative on magnetic-check functions, and $W_r\leq\cC_r^\dagger(P_0)$.
\end{lemma}
\begin{proof}
Assume $L\geq64r$ and put $n=\lfloor L/(16r)\rfloor\geq4$.
One circular partition has boundaries $b_i=\lfloor iL/n\rfloor$.
A second uses midpoint boundaries
$c_i=\lfloor(b_i+b_{i+1})/2\rfloor$, with periodic lifts.
The first block lengths are between $16r$ and $32r$, the second between $16r-1$ and $33r$, and a $b$ boundary is at distance at least $8r-1$ from a $c$ boundary.

Every interval of diameter at most $r$ has margin at least $2r$ in a block of one partition. If it fails this in the first partition, all its points lie within $3r$ of one $b$ boundary, hence more than $2r$ from any $c$ boundary. Choosing either partition in each coordinate gives eight three-dimensional block layers.

In a block $[\mathrm{lo},\mathrm{hi}]^3$, use the inner cubical ball
$D=[\mathrm{lo}+1,\mathrm{hi}-1]^3$. Measure magnetic checks on edges whose endpoints lie in
$[\mathrm{lo}+3,\mathrm{hi}-3]^3$, and select negative connected components whose vertices all lie in
$[\mathrm{lo}+5,\mathrm{hi}-5]^3$. Every edge incident to a selected vertex is measured. A selected component is therefore a complete component of the global syndrome, not a fragment artificially closed at a boundary.

Fill each selected even cycle inside $D$ using $H_1(D;\F_2)=0$, with a deterministic choice, and apply its $Z$ membrane. This removes the component and changes no other component or electric sign. Disjoint blocks in a layer have disjoint physical interiors. After eight layers, each component shorter than $r$ has either already disappeared or remains unchanged until a block covering it with the required guard is reached.

Each branch has a Kraus operator of the form $Z^\Sigma P_\alpha(B)$. Retaining the measurement and work registers in a product-ancilla Stinespring dilation turns each block into a unitary supported inside that block. A block has coordinate side at most $33r$ and graph diameter at most $99r$. Eight layers have causal radius at most $792r<1024r$ in both directions. No bound on the number of nearest-neighbor gates used within a block is inferred.

The output magnetic syndrome is a deterministic function $F_r$ of the input syndrome. Therefore, for any magnetic-check function $f$,
\begin{equation}\label{eq:deterministic-dual}
 \cC_r^\dagger(f(B))=\sum_{u\in\cC}f(F_r(u))\Pi_u,
\end{equation}
where $\cC=\operatorname{im}\partial_2$ and $\Pi_u$ includes all electric and logical degrees of freedom. This proves magnetic-algebra multiplicativity and \eqref{eq:cleanup-effect} on coherent inputs.
\end{proof}

\subsection{Fermionic strings without an electric-vacuum assumption}
\begin{lemma}[Local magnetic-only string relations]\label{lem:local-strings}
The dressed elementary hops below are Hermitian involutions, commute with the magnetic checks, and flip the two adjacent electric checks. Distinct dual edges incident at one tetrahedron have anticommuting hops; disjoint dual edges commute. A closed hopping word in a controlled ball is a product of magnetic checks up to scalar phase, with no electric-check factor. Hence two paths with the same endpoints whose union lies in such an injective controlled ball act identically on the magnetic-vacuum sector after a scalar phase adjustment, independently of electric signs and logical labels.
\end{lemma}
\begin{proof}
Choose a consistent orientation. For a face $f$, let $t_-(f)$ be the unique adjacent tetrahedron whose orientation parity plus the face's missing-vertex index is odd. Set
\begin{equation}\label{eq:hops}
 U_f=X_fZ^{Ce_f},\qquad
 T_f=iX_fZ^{Ce_f+\partial t_-(f)}.
\end{equation}
The dressing makes $T_f$ Hermitian, with $T_f^2=\I$. It commutes with magnetic checks and flips exactly the two adjacent electric checks.

On a tetrahedron, the bare $U_f,U_g$ anticommute precisely for equal missing-vertex parity. The electric dressings add the two orientation-adjusted parities, making every distinct pair of incident dual edges anticommute. Disjoint dual edges commute. Thus the pairing of arbitrary dual chains is
$ (\partial x)\cdot(\partial y)$.
In particular three open arms with one common endpoint pairwise anticommute, whereas a closed hopping product commutes with every $T_f$ and $A_t$.

For a closed product in a controlled ball, relative cohomology supplies a local magnetic product with the same $X$ vector. Their ratio is pure $Z$ and commutes with every $T_f$ and $A_t$, hence with every $U_f$. Since the $X$ vectors of the $U_f$ are the individual face vectors, the ratio is scalar. The closed word is consequently a magnetic-check product up to phase, with no residual electric factor. Two local paths with the same endpoints act identically on the relevant $B_e=+1$ sector after a scalar phase adjustment. Winding logical strings are not used in this argument.
\end{proof}

\subsection{Explicit corridors}
Let $a$ be the preparation radius, $s_0=a+8$, and $w=a+4$. Choose endpoint centers
$B=(0,0,0)$,
$A=(-10s_0,0,0)$,
$C=(0,10s_0,0)$, and
$D=(10s_0,0,0)$.
Endpoint regions are cubes of radius $3s_0$. The principal arms are the axis routes from $B$ to $A,C,D$. For the pairs $AB$, $BD$, $AC$, and $CD$, choose alternatives that rise to height $10s_0$, connect there, and descend. The $AC$ and $CD$ top corners are respectively
$(-10s_0,10s_0,10s_0)$ and $(10s_0,10s_0,10s_0)$.

An integer cubical path has a dual-graph realization within a fixed four-coordinate halo: the six tetrahedra of a unit cube have connected dual graph of diameter three, and every external square face has two triangular ports. Join successive ports and erase repeated loops. The halo also contains elementary-hop supports and anchor offsets. After dressing by a radius-$a$ unitary, the tubes have radius at most $w$. Outside endpoint cubes of radius $2s_0$, each main path is at least $2s_0$ from its alternative, while $2w<2s_0$. Their dressed intersections are confined to endpoint regions. Paths, fills, and dressed constraints fit in
$R=[-20s_0,20s_0]^3$; the undressed fills fit inside the radius-$12s_0$ chart. The condition $L\geq100s_0$ makes those charts injective.

\subsection{A dimension-independent deficit with phases retained}
The exchange test is the hopping-operator criterion of Levin and Wen~\cite[Sec.~III, Eq.~(4)]{levinwen2003}. The quantitative overlap argument follows Li, Lee, and Yoshida~\cite[Sec.~IV]{li2024}, with the corridors and bosonic-ancilla conventions fixed here.
\begin{lemma}[Local bosonic overlap deficit]\label{lem:overlap}
Let $a\geq0$, put $s_0=a+8$, and assume $L\geq100s_0$. Let $U$ be a bosonic unitary on the physical qubits and locally attached bosonic ancillary factors, with causal radius at most $a$ in both directions. Select magnetic edges whose two endpoints lie in the undressed radius-$12s_0$ cube, and extend their checks by the identity on local ancillas. Any state satisfying all corresponding dressed constraints $U^\dagger B_eU=+1$ has product-vacuum weight at most $1-10^{-4}$ in the protected radius-$20s_0$ chart. The bound has no dependence on local bosonic ancilla dimensions. The product vacuum includes the local dilation registers.
\end{lemma}
\begin{proof}
Let $P_1,P_2,P_3$ be the three arm Paulis and $M_i=U^\dagger P_iU$ their dressed forms. Rephase the arms if needed. The exchange identity is
\begin{equation}\label{eq:exchange}
 F:=M_3M_2M_1=M_1M_3M_2=-M_1M_2M_3=:-G .
\end{equation}
Every product of the $M_i$ has causal radius at most $2a$: intermediate $UU^\dagger$ factors cancel and the bare product is an on-site Pauli product. This observation supplies disjoint endpoint backward cones.

Consider a possibly mixed local state with the required dressed loop constraints and product-vacuum weight $p$ in $R$. Purification and projection onto that vacuum give vector error
$t_{\rm v}=\sqrt{2-2\sqrt p}\leq\sqrt{2(1-p)}$.
For each of $M_1$, $M_3$, $M_2M_1$, and $M_3M_2$, deformability gives an alternative with the same action on the constrained purification. On the product vacuum, the two string outputs differ by at most $2t_{\rm v}$. Projecting the nonendpoint sites back to vacuum therefore loses probability at most $4t_{\rm v}^2$.

For this product input the two endpoint reduced states factor exactly, because their backward cones under the dressed Pauli circuit are disjoint. Their largest-eigenvalue product is at least $1-4t_{\rm v}^2$. Combining the corresponding endpoint eigenprojector with the nonendpoint vacuum projector gives a product-vector approximation of error at most
$e=4t_{\rm v}$.
No factorization of the original constrained state is assumed.

Choose the $A$ endpoint eigenvector consistently for $M_1$ and $M_2M_1$, since their $A$ reductions are identical. The two expressions
$F=M_3(M_2M_1)=M_1(M_3M_2)$
give product-vector approximants at distance at most $4e$. Their $B$ reductions allow the $B$ endpoint vector for $M_3$ to be aligned with that of $M_1$ within $4\sqrt2\,e$, with a compensating phase on its partner. Thus the $M_3$ approximation error is
$e_3=(1+4\sqrt2)e$.
The first two approximations imply that $M_2$ maps the common $B$ endpoint vector to the $C$ vector within $2e$. Respecting the spectator endpoint supports, the $F$ and $G$ outputs are consequently within $e+e_3$ and $e_3+3e$ of the same vector. Hence
\begin{equation}\label{eq:overlap-number}
 2=\norm{F\ket0-G\ket0}
   \leq(24+32\sqrt2)t_{\rm v}.
\end{equation}
If $1-p<10^{-4}$, the right side is less than $0.980$, a contradiction. This proves the conservative deficit $p\leq1-10^{-4}$ with arbitrary local bosonic dimensions. The phases in \eqref{eq:exchange} have not been discarded.
\end{proof}

\subsection{Sequential amplification and the subset version}
\begin{lemma}[Packed and selected-subset bounds]\label{lem:packed}
For $s_0=a+8$ and $L\geq100s_0$, pack the protected boxes below at pitch $50s_0$. Let $P_J$ impose the magnetic checks whose edges have both endpoints in the undressed radius-$12s_0$ cubes of a chosen subset $J$. Every $\omega\in\cF_a$ satisfies
\[
 \Tr(P_J\omega)\leq(1-10^{-4})^{|J|}.
\]
The statement includes reductions over local ancillas and convex mixtures. Applied after guarded cleanup, it gives both \eqref{eq:free} and \eqref{eq:subset}.
\end{lemma}
\begin{proof}
Place box centers at
$(25s_0+50s_0i_x,25s_0+50s_0i_y,25s_0+50s_0i_z)$.
There are $\lfloor L/(50s_0)\rfloor^3$ protected radius-$20s_0$ boxes, separated by at least $10s_0$ even across the periodic cut.

For any chosen subset $J$, let $P_J$ impose its local loop constraints on a shallow pure preparation $U\ket0$. If
$p=\norm{P_JU\ket0}^2>0$, the normalized state
$\ket\phi=U^\dagger P_JU\ket0/\sqrt p$
satisfies the selected dressed constraints and has
$|\inner0\phi|^2=p$.
Sequentially project its selected protected boxes onto their product vacua. Every preceding projector commutes with the needed constraints in a later disjoint box; each nonzero conditional branch still has the local deficit. Since the global vacuum projector is bounded by the product of these regional projectors,
$p\leq(1-\epsz)^{|J|}$.
Zero conditional branches already satisfy the bound. Retaining the cleanup registers, using \eqref{eq:deterministic-dual}, and taking convex mixtures proves both \eqref{eq:free} and \eqref{eq:subset}. This is the selected-subset use of the established anomaly-and-packing method, not an independence assertion.
\end{proof}

\section{Cluster normalization details and the sufficient envelope}\label{app:envelope}
\subsection{Why the scalar cluster theorem applies only where used}
For short species, all activities lie in the central commutative algebra. Their hard-core logarithm is the ordinary Ursell expansion
\begin{equation}
 \log Z_{\rm s}
 =\sum_{k\geq1}\frac1{k!}
   \sum_{\gamma_1,\ldots,\gamma_k\ {\rm short}}
   \varphi^{\rm T}(\gamma_1,\ldots,\gamma_k)
                   \Omega_{\gamma_1}\cdots \Omega_{\gamma_k},
\end{equation}
where $\varphi^{\rm T}$ sums $(-1)^{|E|}$ over connected incompatibility graphs on the occurrences; a species is incompatible with itself. The standard hard-core tree bound~\cite{kotecky1986,fernandez2007}, with
$w_\gamma=e^{\eta|\gamma|}\norm{\Omega_\gamma}$, is controlled by the rooted recursion
\[
 T_\gamma=\exp\!\left(\sum_{\gamma'\not\sim\gamma}
                                  w_{\gamma'}T_{\gamma'}\right).
\]
Iteration from one remains below $e^{|\gamma|}$ because
$\sum_{\gamma'\not\sim\gamma}w_{\gamma'}e^{|\gamma'|}
 \leq b_{\rm ov}|\gamma|Q_\eta\leq|\gamma|$.
Marking an occurrence containing a fixed label bounds all clusters meeting that label, including repeated species, and gives \eqref{eq:cluster}. The argument is uniform after deleting species and allows signed Hermitian activities. More explicitly, the convergence criterion excludes zeros in each joint-check sector throughout radial interpolation of the short activities from zero. Each sector partition is real along this interpolation and begins at one, so it remains positive. Absolute convergence therefore selects a Hermitian logarithm and gives the positive central $Z_{\rm s}$.

In the exact gas, group first by the compatible long family. Its contribution is
$(\prod_{\gamma\in\Gamma_{\rm l}}\Omega_\gamma)Z_{\rm s}(\Gamma_{\rm l})$.
Equation~\eqref{eq:deleted} gives
$\norm{Z_{\rm s}^{-1}Z_{\rm s}(\Gamma_{\rm l})}
 \leq e^{\sum_{\gamma\in\Gamma_{\rm l}}|\gamma|}$.
The remaining sum is bounded by the product over all long species of
$1+\norm{\Omega_\gamma}e^{|\gamma|}$, minus one. This proves \eqref{eq:relative}. Centrality justifies the restricted ratio; scalar overcounting justifies dropping compatibility. Neither step assumes commutativity of incompatible long matrices.

\begin{figure}[tbp]
\centering
\includegraphics[width=0.65\textwidth]{normalization_bound.pdf}
\caption{The exact function in Theorem~\ref{thm:normalization}, evaluated on $0\leq t<1$. The horizontal variable is the stated relative operator bound. This is a display of an analytic upper bound, not a measured state distance; in particular it does not assign values to the physical constants or sector probabilities.}\label{fig:normalization-bound}
\end{figure}

\subsection{An explicit closed small-field envelope}
For $q\leq1$ and $a_u\leq1/2$, $u\leq eq$, $v\leq eq^2/2$, and $a_v\leq a_u$. Thus
\begin{equation}\label{eq:envelope}
 \Qf\leq C_2q^2+C_4q^4,\qquad
 C_2=\tfrac78e^{2+\eta},\qquad
 C_4=2e^{11+4\eta}b_{\rm ov}^3.
\end{equation}
The first term bounds the three small-species terms and the second bounds the full remaining geometric tail. Let
$T=\min\{1/(2b_{\rm ov}),\,\delta_T/[4K_{\mathrm{fill}}S_3(\eta)]\}$.
The explicit condition
\begin{samepage}
\begin{equation}\label{eq:envelope-condition}
 q\leq\min\left\{
 1,\ \frac1{2e^{3+\eta}b_{\rm ov}},\
 \sqrt{\frac{T}{2C_2}},\
 \left(\frac{T}{2C_4}\right)^{1/4}
 \right\}
\end{equation}
implies the size-independent criterion, with $b_{\rm ov}\Qf\leq1/2$.\par
\end{samepage}
Fixing $J_e,J_m,\eta$ and letting $\beta$ decrease to
$\beta_0=(\log13)/(2J_m)$ from above, the square-root condition becomes limiting sufficiently near that margin. One sufficient envelope is
\[
 \lambda_{\rm suff}(\beta)\sim
 \frac{e^{-2\beta_0h_*}}
      {\beta_0\sqrt{8K_{\mathrm{fill}}S_3(\eta)C_2}}\sqrt{\delta_T}.
\]
The comparison concerns sufficient estimates inside this proof. $\beta_0$ is a contour-counting threshold, not a determined thermodynamic critical point. At the finite example in the main text the four-site tail, not the asymptotic quadratic term, is the larger contribution.

\section{Physical Pauli masking and the channel cover}\label{app:mask}
Let $\cS_{\rm rep}$ be the commuting Pauli group generated by the checks being reported; the magnetic group suffices for the predicates used here. Let $\mathcal P=\F_2^{2N}$ be Paulis modulo phase, and let
$\chi:\mathcal P\to\cC_{\rm rep}$ be the surjective reported-syndrome shift map. Its kernel is the symplectic orthogonal $\cS_{\rm rep}^\perp$. An arbitrary fixed detector has effects $M_y$ for raw bit strings, including strings violating check relations. Averaging physical masks and unmasking gives
\begin{equation}\label{eq:averaged-povm}
 \overline M_y=\frac1{|\mathcal P|}\sum_P
          P^\dagger M_{y+\chi(P)}P,\qquad
 Q^\dagger\overline M_yQ=\overline M_{y+\chi(Q)}.
\end{equation}
For $Q\in\ker\chi$, invariance and Pauli expansion put $\overline M_y$ in
$\spanop((\cS_{\rm rep}^\perp)^\perp)=\spanop\cS_{\rm rep}$. This removes both inter-syndrome coherences and all within-sector matrix dependence for the reported check group. Write
$\overline M_y=\sum_s k_y(s)\Pi_s$.
Covariance and surjectivity give $k_y(s)=k_{y+s}(0)$; positivity and POVM normalization make $p(e):=k_e(0)$ a probability law. Therefore
\begin{equation}\label{eq:additive-channel}
 \overline M_y=\sum_s p(y+s)\Pi_s .
\end{equation}
The law need not be weak, known, spatially independent, or local.

For completeness, choose a binary relation matrix $\mathsf H$ with
$\ker\mathsf H=\cC_{\rm rep}$, and a section $t$ on its image satisfying
$\mathsf Ht(d)=d$ and $t(0)=0$. Set
$R(y)=y+t(\mathsf Hy)$, with binary addition. This maps into the admissible code and obeys
$R(y+c)=R(y)+c$ and $R(c)=c$ for valid $c$. No geometric locality of this algebraic repair is needed for the stated arbitrary-detector soundness or honest ideal-detector completeness. For a diagonal predicate
$W_f=\sum_sf(s)\Pi_s$, the averaged repaired acceptance effect is
\begin{equation}\label{eq:effect-convex}
 \overline E_f
 =\sum_e p(e)P_{R(e)}^\dagger W_fP_{R(e)},\qquad
 \chi(P_c)=c.
\end{equation}
Thus every free-class bound stable under on-site Pauli conjugation transfers unchanged. Full masking is essential: selecting one representative per syndrome shift omits the kernel average and need not eliminate logical dependence. The source record supplies explicit small-system attacks for representative-only masks, leaked keys, and initial source--detector correlations.

\paragraph{Why the kernel average matters.}
For two qubits take the redundant Bell checks $XX,ZZ,-YY$ and
product input $|+0\rangle$. Suppose the masks are restricted to
$Z_1^aX_2^b$, one representative for each syndrome shift
$(a,b,a+b)$. A fixed detector measuring $X_1$ and $Z_2$ learns
$a,b$ and can report $(a,b,a+b)$. Classical unmasking then
returns the all-positive Bell syndrome with probability one,
although any separable state's overlap with its Bell projector
is at most $1/2$. The full independent single-qubit Pauli average
includes the missing kernel masks and restores that bound by
\eqref{eq:effect-convex}. This finite example illustrates the
masking algebra and does not test the lattice anomaly.

For local faulty masks, let $J(\Phi)$ be the unnormalized qubit Choi matrix. From
$\tfrac12\norm{\mathcal E-\id}_\diamond\leq\varepsilon$,
\[
 \norm{J(\mathcal E)-J(\id)}_1\leq4\varepsilon,\qquad
 \Tr[J(\mathcal E)-J(\id)]=0.
\]
Its largest absolute eigenvalue is therefore at most $2\varepsilon$.
Since $J(\mathrm{Depol})=\I/2$, the difference
$J(\id)+4\varepsilon J(\mathrm{Depol})-J(\mathcal E)$ is positive.
This proves \eqref{eq:cover}. The normalized comparison map is trace preserving and independent of the key. Tensor products preserve completely positive domination, which proves \eqref{eq:false} for arbitrary fixed joint detection.

For honest measurement, independent keys and fresh local residuals yield the product channel $\bigotimes_i\overline\Lambda_i$ in the proof of Theorem~\ref{thm:masked}. A local hybrid on the support of $E_j$ gives
\[
 \left|\Tr E_j\left[
       \left(\bigotimes_i\overline\Lambda_i\right)(\rho)-\rho
                    \right]\right|
 \leq\sum_{i\in\supp E_j}\varepsilon_i .
\]
Channels outside that support disappear by trace preservation. The support radius is at most $13s+2$, so $d_{\rm patch}=12(50s)^3$ is conservative. The mean number of tested vertices is bounded by $v_{\rm patch}=(50s)^3$. No independence of resulting patch outcomes is needed.

For nonuniform errors, soundness already has the product form in
\eqref{eq:false}; completeness replaces
$d_{\rm patch}\varepsilon$ by
$M^{-1}\sum_j\sum_{i\in\supp E_j}\varepsilon_i$.
These are specified sufficient budgets. They do not turn a reduced single-site average error measurement into a joint worst-case bound.

\section{A retained finite certificate}\label{app:certificate}
At the field endpoint \eqref{eq:lambda-example}, the retained finite example takes
$L=2^{40}$, $\ell=100000$, $r=256$, and
$\varepsilon=10^{-31}$. It has
$M=223880746185361$ and yields
\begin{equation}\label{eq:paired-example}
 p_{\rm false}<e^{-3350000000},\qquad
 p_{\rm honest}>0.999857 .
\end{equation}
The allowed $\norm{\lambda\sum_iZ_i}$ exceeds $10^{15}$ and $N\varepsilon>1.5\times10^6$. These demonstrate the local character of the sufficient estimates, despite a vacuous global additive-error comparison. They do not describe an experimentally realistic lattice or noise level.

\section{Verification scope and reproducible controls}\label{app:verification}
The evidence has three distinct roles: written all-size arguments, accepted conditional formal results, and finite implementation or arithmetic controls. Table~\ref{tab:formal-scope} identifies the boundary. No missing Lean module is treated as an absent mathematical argument, and no finite calculation is promoted to a thermodynamic proof.

\begin{table}[htbp]
\centering\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
Layer & Written argument & Accepted Lean coverage\\
\midrule
Generated twirl and actual finite connected gas & Physical-check bit average, subset Gibbs operators, Boolean differences, factorization & Finite algebraic identities under explicit locality assumptions\\
Relative comparison and normalization & Central short gas, restricted partition ratio, global and sector normalization & Conditional matrix endpoint; short logarithm and quantitative bounds remain premises\\
Charge-filtered histories & Physical support-four lemma and interaction-picture character selection & Ordered and centered-field cancellations under a character-detection hypothesis\\
Dyson bounds, clusters and geometry & Norm-convergent history estimates, common fillings, torus contour argument, strings and cleanup & Outside the accepted formal scope\\
Masked measurement & Full Pauli-kernel average, subset moments, CP cover, local hybrid and Markov bound & Outside the accepted formal scope\\
\bottomrule
\end{tabularx}
\caption{Written proof and formal scope. The conditional nature of a formal theorem does not erase the written derivations of its physical premises. Conversely, those premises are not discharged by citing the formal endpoint.}\label{tab:formal-scope}
\end{table}

The terminal normalized theorem retains the short-log realization, actual long-activity norms, deleted-log estimate, and smallness as hypotheses, including the saved names \texttt{hshort}, \texttt{hW}, \texttt{hd}, and \texttt{ht1}. The exact declaration-to-source mapping is in the supporting verification note. The retained final records report 41 source files: 27 mathematical and 14 audit modules. Their 1,829 ordinary axiom outputs include repeated checks and are not a count of distinct theorems. Static source and record inspection, rather than a new Lean compilation, was used in this revision.

The historical toolchain is \texttt{v4.35.0-rc4}. The record retains the historical Lake-manifest hash but not the corresponding manifest bytes. Exact clean-machine reproduction of that historical environment is therefore not claimed. This dependency-release limitation does not create an additional mathematical premise in the written theorem.

All four unchanged finite suites were rerun during the independent assessment. The cochain/charge suite passed 587,005 programmed assertions; the actual matrix-activity suite passed 80; the normalized-gas suite passed 455; and the exact-rational certificate suite passed 44. These counts characterize the programs, not statistical evidence for the all-size result. The six-qubit matrix fixture is not a simulation of the fermionic-toric-code phase. Rational enclosures and explicit tails make the certificate decisions; floating-point diagnostic tolerances are recorded separately.

A new finite consistency control reconstructed the dressed hopping algebra on the $L=3$ periodic triangulation, including the seam branching. It passed 52,326 distinct hop-pair checks, 61,236 hop/magnetic-check commutation checks, and 189 elementary closed-word checks for absence of an electric residue. This added verification control neither proves the all-size geometric statements nor strengthens them. Its source and JSON result are included separately from the unchanged accepted evidence.

The figure scripts evaluate the stated formulas or draw the specified geometry. Their display values are not used in place of the rational certificate. The full cumulative scientific archive, accepted formal companion, and selected analytic derivations remain unchanged in the package. No new physical theorem, optimized threshold, broader noise model, or stronger preparation obstruction is incorporated in this revision.

\par\medskip
\bibliographystyle{unsrtnat}
\bibliography{references}

\begin{thebibliography}{24}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Zhou et~al.(2025)Zhou, Cheng, Rakovszky, von Keyserlingk, and
  Ellison]{zhou2025}
Shu-Tong Zhou, Meng Cheng, Tibor Rakovszky, Curt von Keyserlingk, and Tyler~D.
  Ellison.
\newblock {Finite-temperature quantum topological order in three dimensions}.
\newblock \emph{Physical Review Letters}, 135:\penalty0 040402, 2025.
\newblock \doi{10.1103/n9sq-8cxw}.
\newblock URL \url{https://arxiv.org/abs/2503.02928v3}.

\bibitem[Thorngren(2026)]{thorngren2026}
Ryan Thorngren.
\newblock {Perturbatively Stable Self-Correcting Classical Memory from Gauge
  Averaging}, 2026.
\newblock URL \url{https://arxiv.org/abs/2607.20605v1}.

\bibitem[Fr{\"o}hlich et~al.(2001)Fr{\"o}hlich, Rey-Bellet, and
  Ueltschi]{froehlich2001}
J{\"u}rg Fr{\"o}hlich, Luc Rey-Bellet, and Daniel Ueltschi.
\newblock {Quantum lattice models at intermediate temperatures}.
\newblock \emph{Communications in Mathematical Physics}, 224:\penalty0 33--63,
  2001.
\newblock \doi{10.1007/s002200100530}.
\newblock URL \url{https://arxiv.org/abs/math-ph/0012011v3}.

\bibitem[De~Roeck et~al.(2015)De~Roeck, Maes, Neto{\v c}n{\'y}, and
  Sch{\"u}tz]{deroeck2015}
Wojciech De~Roeck, Christian Maes, Karel Neto{\v c}n{\'y}, and Marius
  Sch{\"u}tz.
\newblock {Locality and nonlocality of classical restrictions of quantum spin
  systems with applications to quantum large deviations and entanglement}.
\newblock \emph{Journal of Mathematical Physics}, 56:\penalty0 023301, 2015.
\newblock \doi{10.1063/1.4906767}.
\newblock URL \url{https://arxiv.org/abs/1312.4782v2}.

\bibitem[Li et~al.(2025)Li, Lee, and Yoshida]{li2024}
Zhi Li, Dongjin Lee, and Beni Yoshida.
\newblock {How Much Entanglement Is Needed for Topological Codes and Mixed
  States with Anomalous Symmetry?}
\newblock \emph{Physical Review X}, 15:\penalty0 021090, 2025.
\newblock \doi{10.1103/pw12-kdjx}.
\newblock URL \url{https://arxiv.org/abs/2405.07970v3}.

\bibitem[Hsin et~al.(2025)Hsin, Kobayashi, and Prem]{hsin2025}
Po-Shen Hsin, Ryohei Kobayashi, and Abhinav Prem.
\newblock {Higher-Form Anomalies Imply Intrinsic Long-Range Entanglement},
  2025.
\newblock URL \url{https://arxiv.org/abs/2504.10569v2}.

\bibitem[Ma et~al.(2026)Ma, Khemani, and Sang]{ma2026}
Ruochen Ma, Vedika Khemani, and Shengqi Sang.
\newblock {Circuit-based characterization of finite-temperature quantum phases
  and self-correcting quantum memory}, 2026.
\newblock URL \url{https://arxiv.org/abs/2509.15204v3}.

\bibitem[Zhang and Gopalakrishnan(2025)]{zhang2025}
Yifan~F. Zhang and Sarang Gopalakrishnan.
\newblock {Stability of mixed-state phases under weak decoherence}, 2025.
\newblock URL \url{https://arxiv.org/abs/2511.01976v1}.

\bibitem[Kuwahara and Saito(2022)]{kuwahara2022}
Tomotaka Kuwahara and Keiji Saito.
\newblock Exponential clustering of bipartite quantum entanglement at arbitrary
  temperatures.
\newblock \emph{Physical Review X}, 12:\penalty0 021022, 2022.
\newblock \doi{10.1103/PhysRevX.12.021022}.
\newblock URL
  \url{https://journals.aps.org/prx/pdf/10.1103/PhysRevX.12.021022}.

\bibitem[Cong et~al.(2024)Cong, Maskara, Tran, Pichler, Semeghini, Yelin, Choi,
  and Lukin]{cong2024}
Iris Cong, Nishad Maskara, Minh~C. Tran, Hannes Pichler, Giulia Semeghini,
  Susanne~F. Yelin, Soonwon Choi, and Mikhail~D. Lukin.
\newblock {Enhancing Detection of Topological Order by Local Error Correction}.
\newblock \emph{Nature Communications}, 15:\penalty0 1527, 2024.
\newblock \doi{10.1038/s41467-024-45584-6}.
\newblock URL \url{https://arxiv.org/abs/2209.12428v2}.

\bibitem[Chen and Kapustin(2019)]{chenkapustin2019}
Yu-An Chen and Anton Kapustin.
\newblock Bosonization in three spatial dimensions and a 2-form gauge theory.
\newblock \emph{Physical Review B}, 100:\penalty0 245127, 2019.
\newblock \doi{10.1103/PhysRevB.100.245127}.
\newblock URL \url{https://arxiv.org/abs/1807.07081v2}.

\bibitem[Chen and Tata(2023)]{chen2023}
Yu-An Chen and Sri Tata.
\newblock {Higher cup products on hypercubic lattices: application to lattice
  models of topological phases}.
\newblock \emph{Journal of Mathematical Physics}, 64:\penalty0 091902, 2023.
\newblock \doi{10.1063/5.0095189}.
\newblock URL \url{https://arxiv.org/abs/2106.05274v2}.

\bibitem[Lessa et~al.(2025)Lessa, Sang, Lu, Hsieh, and Wang]{lessa2025}
Leonardo~A. Lessa, Shengqi Sang, Tsung-Cheng Lu, Timothy~H. Hsieh, and Chong
  Wang.
\newblock {Higher-form anomaly and long-range entanglement of mixed states},
  2025.
\newblock URL \url{https://arxiv.org/abs/2503.12792v1}.

\bibitem[Mann and Minko(2024)]{mann2024}
Ryan~L. Mann and Romy~M. Minko.
\newblock Algorithmic cluster expansions for quantum problems.
\newblock \emph{PRX Quantum}, 5:\penalty0 010305, 2024.
\newblock \doi{10.1103/PRXQuantum.5.010305}.
\newblock URL \url{https://doi.org/10.1103/PRXQuantum.5.010305}.

\bibitem[Koteck{\'y} and Preiss(1986)]{kotecky1986}
R.~Koteck{\'y} and D.~Preiss.
\newblock {Cluster expansion for abstract polymer models}.
\newblock \emph{Communications in Mathematical Physics}, 103:\penalty0
  491--498, 1986.
\newblock \doi{10.1007/BF01211762}.
\newblock URL \url{https://doi.org/10.1007/BF01211762}.

\bibitem[Fern{\'a}ndez and Procacci(2007)]{fernandez2007}
Roberto Fern{\'a}ndez and Aldo Procacci.
\newblock {Cluster expansion for abstract polymer models. New bounds from an
  old approach}.
\newblock \emph{Communications in Mathematical Physics}, 274:\penalty0
  123--140, 2007.
\newblock \doi{10.1007/s00220-007-0279-2}.
\newblock URL \url{https://arxiv.org/abs/math-ph/0605041v2}.

\bibitem[Reeb et~al.(2011)Reeb, Kastoryano, and Wolf]{reeb2011}
David Reeb, Michael~J. Kastoryano, and Michael~M. Wolf.
\newblock {Hilbert's projective metric in quantum information theory}.
\newblock \emph{Journal of Mathematical Physics}, 52:\penalty0 082201, 2011.
\newblock \doi{10.1063/1.3615729}.
\newblock URL \url{https://arxiv.org/abs/1102.5170v2}.

\bibitem[Gottesman(1997)]{gottesman1997}
Daniel Gottesman.
\newblock \emph{{Stabilizer Codes and Quantum Error Correction}}.
\newblock PhD thesis, California Institute of Technology, 1997.
\newblock URL \url{https://arxiv.org/abs/quant-ph/9705052v1}.

\bibitem[Teretenkov(2022)]{teretenkov2022}
A.~E. Teretenkov.
\newblock {Effective Gibbs state for averaged observables}.
\newblock \emph{Entropy}, 24:\penalty0 1144, 2022.
\newblock \doi{10.3390/e24081144}.
\newblock URL \url{https://arxiv.org/abs/2110.14407v3}.

\bibitem[Beale and Wallman(2023)]{beale2023}
Stefanie~J. Beale and Joel~J. Wallman.
\newblock {Randomized compiling for subsystem measurements}, 2023.
\newblock URL \url{https://arxiv.org/abs/2304.06599v1}.

\bibitem[Sen et~al.(2021)Sen, Srivastava, Mal, {Sen(De)}, and Sen]{sen2021}
Kornikar Sen, Chirag Srivastava, Shiladitya Mal, Aditi {Sen(De)}, and Ujjwal
  Sen.
\newblock {Noisy quantum input loophole in measurement-device-independent
  entanglement witnesses}.
\newblock \emph{Physical Review A}, 104:\penalty0 012429, 2021.
\newblock \doi{10.1103/PhysRevA.104.012429}.
\newblock URL \url{https://arxiv.org/abs/2012.09089v1}.

\bibitem[Impagliazzo and Kabanets(2010)]{impagliazzo2010}
Russell Impagliazzo and Valentine Kabanets.
\newblock {Constructive Proofs of Concentration Bounds}.
\newblock In \emph{Approximation, Randomization, and Combinatorial
  Optimization. Algorithms and Techniques}, volume 6302 of \emph{Lecture Notes
  in Computer Science}, pages 617--631, 2010.
\newblock \doi{10.1007/978-3-642-15369-3_46}.
\newblock URL \url{https://eccc.weizmann.ac.il/report/2010/072/}.

\bibitem[Jen{\v c}ov{\'a} and Pl{\'a}vala(2016)]{jencova2016}
Anna Jen{\v c}ov{\'a} and Martin Pl{\'a}vala.
\newblock {Conditions for optimal input states for discrimination of quantum
  channels}.
\newblock \emph{Journal of Mathematical Physics}, 57:\penalty0 122203, 2016.
\newblock \doi{10.1063/1.4972286}.
\newblock URL \url{https://arxiv.org/abs/1603.01437v3}.

\bibitem[Levin and Wen(2003)]{levinwen2003}
Michael Levin and Xiao-Gang Wen.
\newblock Fermions, strings, and gauge fields in lattice spin models.
\newblock \emph{Physical Review B}, 67:\penalty0 245316, 2003.
\newblock \doi{10.1103/PhysRevB.67.245316}.
\newblock URL \url{https://arxiv.org/abs/cond-mat/0302460v2}.

\end{thebibliography}
\end{document}